\documentclass[11pt]{article}
\usepackage[margin=1.08in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\newcommand{\E}{\mathbb{E}}
\newcommand{\Pp}{\mathbb{P}}

\hypersetup{pdftitle={Testing bounds on Markov path length with exponential deadlines},pdfauthor={Robert Barritz}}
\title{\LARGE Testing bounds on Markov path length\\ with exponential deadlines}
\author{Robert Barritz\\[2pt]
{\small Prepared with substantive AI assistance}\\[2pt]
{\small Independent researcher}}
\date{\small Preprint \(\cdot\) Version 1 \(\cdot\) 23 December 2026}
\begin{document}
\maketitle

\begin{abstract}
A finite continuous-time Markov chain races against independent exponential deadlines. We bound the longest simple path to success in each mixture component and allow loops, failure and arbitrary static mixtures. An exact reduction to serial stages with private return excursions yields the finite-sample closure, with a simpler representation at three consecutive settings. At fixed one-deadline win probability, an equal-rate serial chain attains a sharp lower bound for all subsequent probabilities, and a joint inequality bounds their simultaneous excesses. A convex-order comparison further yields sharp two-sided residual bounds and a stronger delayed-deadline test using just two measured probabilities. The path cap also bounds relative variance of proper successful waits. For every fixed path cap, finitely many samples distinguish a harmonic waiting law from the constrained class, yet every prescribed finite grid can be matched by an unrestricted acyclic chain. Exact certificates distinguish cap four from that law and show that three consecutive settings never distinguish cap five. In a double-dot rate model, the minimum simple successful path cap is three for one marked transition and two for the reverse transition.
\end{abstract}

\noindent\textbf{Assurance status.} \textbf{All proved results in this paper are formalized and verified in Lean.} This covers the mapped mathematical results and exact numerical examples under the stated model assumptions. The evidence comprises a complete source-only Lean replay of Revision 5 and a separately rebuilt corrected Revision 7 module, with the other sources unchanged. Later editorial clarifications are traced to those verified statements. AI reviewers reconstructed mathematical arguments, checked numerical examples and independently rebuilt selected proof modules. The principal claims remain provisional. A full fresh replay of this distributed Version 1 project by an external reviewer and definitive priority remain open. External scientific assertions are outside the formal proof check. The literature comparison identifies earlier results and records limits of the search. The mathematical conclusions concern the stated Markov models and deadline assumptions. The double-dot example uses published rate estimates. No human mathematical examination of this edition or experimental test is recorded.

\section{Introduction}

Suppose a device can eventually report success, perhaps after repeated excursions through the same states. We observe whether that report precedes a reference event. If the reference event arrives after an independent exponential waiting time, the win probability is a Laplace transform of the device's success time. Adding a second or third independent reference with the same rate gives more samples of that transform.

We ask what these samples say about a proposed constraint on the device. The constraint is a bound on the longest simple successful path in a continuous-time Markov representation. A path is simple when it has no repeated vertices. A successful trajectory can be arbitrarily longer than this bound by returning to states already visited. The bound can also be far smaller than the number of states. For example, a hub that jumps to any of many leaves, all of which return to the hub, may have only one simple successful step from the hub.

Our first-return decomposition gives a path-preserving serial representation, a finite-sample closure and a reduction at three consecutive settings. The comparison replaces return excursions by exponential stages and equalizes those stages while holding the first sample fixed. Theorem~\ref{thm:joint} shows that, at a matched first probability, the excess at setting \(k\) is at most \(\binom{k}{2}\) times the excess at setting two. In Theorem~\ref{thm:sep} we fix a path cap and a positive reference rate first, then find a finite grid that excludes a harmonic waiting law. In Theorem~\ref{thm:fit} we instead fix the grid first and construct an acyclic chain of unrestricted size that matches it exactly. The difference in these quantifiers explains how the two results coexist. Section~\ref{sec:headstart} extends these bounds to convex order, delayed-reference tests and fixed-mean variation. The certified examples and double-dot calculations illustrate the limits of inference from finitely many probabilities and from the complete verdict-time law.

Classical phase-type (PH) theory is directly relevant. Aldous and Shepp obtained Erlang's least-variance property at fixed PH order \cite{AS}, and O'Cinneide proved a convex-order comparison with the Erlang law of equal mean and fixed PH representation order \cite[Theorem 3]{OC}. His proof uses a geometric return decomposition and decouples occupation times \cite[Theorem 5 and Section 3]{OC}. For acyclic representations, Commault and Mocanu prove the variance bound in terms of the longest path itself \cite[Corollary 1]{CommaultMocanu}. Escola et al. derive a state-count variance bound using geometric return loops followed by a final transit in a reduced network \cite[Appendix A.1]{Escola}. This induction also admits a simple-path refinement, discussed after Proposition~\ref{prop:variance}. For a proper PH law \(H\) of order at most \(m\), tilting by \(e^{-sT}/H(s)\) preserves the order by conditioning on absorption before independent killing. The variance inequality for the tilted law gives
\[
 \frac{d^2}{ds^2} H(s)^{-1/m}
 =\frac{H(s)^{-1/m}}{m}
 \left(\frac{(\E_s T)^2}{m}-\operatorname{Var}_s(T)\right)\le0.
\]
Thus the familiar single-coordinate lower envelope at fixed \(H(1)\) follows by concavity. Our cap bounds simple successful paths in graphs with cycles and potentially arbitrarily many states. The joint excess inequality and the fixed-transform convex-order comparison apply to static mixtures, including failure. Related moment bounds are studied in \cite{MomentBounds}. He, Zhang and Vera derive extremal Laplace-transform bounds under constraints on PH generators, including the sum of absorption rates \cite{HeZhangVera}. These constraints differ from a simple-path cap with a first-sample calibration.

In statistical kinetics, Barato and Seifert link cycle-time fluctuations of unicyclic reactions to network size, with higher-moment bounds proved for two-state cycles and supported numerically for larger cycles \cite{BaratoSeifert}. Valleriani, Li and Kolomeisky identify the length of a shortest route from the leading power of a first-passage density \cite{VallerianiLi}; related work extends the early-time method to nonexponential dwell times \cite{LiValleriani}. Our analysis instead constrains the longest simple successful route through finite deadline probabilities.

The first-return expansion uses the classical last-exit structure of loop-erased walks \cite[Propositions 3.1--3.2]{Lawler}. Norris, Peres and Zhai condition a discrete-time hitting path on its loop erasure, using independent returning segments to establish bounds for reversible chains \cite[Sec.~4]{NorrisPeresZhai}. Miclo's spectral representation covers reversible killed chains in both discrete and continuous time \cite[Theorems 1.1--1.2]{Miclo}. Our use of continuous holding-time transforms requires no reversibility and gives normalized geometrically infinitely divisible factors, an exact realization preserving the simple-path cap, and a closure for the sampled transform vectors. Maier and O'Cinneide characterize PH laws by closure under convolution, mixture and geometric mixture \cite{MaierOC}. Mocanu and Commault establish sparse monocyclic representations \cite{Mocanu}. The issue in Theorems~\ref{thm:private}--\ref{thm:closure} is preservation of a prescribed simple successful path cap, including through private return excursions and limits. The finite interpolation proof uses Erlang approximations and interior convex geometry, alongside existing mixed-Erlang moment matching and direct finite-transform fitting \cite{MixedErlang,HorvathFit}. The characterization of PH distributions already excludes the harmonic target as a single finite PH law \cite{HorvathTelek}; our separation result concerns the weak closure of a larger mixture class. Related harmonic and kinetic problems include \cite{BattagliolaPeralta,Zhang}. The contribution examined here is the combination of a simple-path cap, joint finite-deadline tests and finite separation despite arbitrary loops and mixtures. Known PH order, representation and fitting results provide the precedents above. The companion literature record details the comparison and its access limits.

\section{Model and a first-return decomposition}\label{sec:path}

A specification gives a finite continuous-time Markov chain with finite transition rates, a starting distribution supported on nonterminal states, and distinct absorbing success and failure states. Any transition designated as success is redirected to the success state. Any designated failure is treated in the same way. Other trajectories may continue forever. Let \(T\) be the time of the first success jump, with \(T=\infty\) when that jump never occurs. A history-dependent rule for success must be incorporated into the chain's state before counting paths. A nonterminal state with zero total exit rate can be given an artificial positive-rate transition to failure: this preserves the finite successful waiting-time law and all simple successful routes.

Every simple directed path of positive-rate edges from an admissible start to success has at most \(m\) edges, including its final edge. The common integer \(m\ge1\) applies across all specifications. For each specification the reference times are independent exponentials of rate \(\mu>0\), independent also of the chain. The chain and reference rate can vary with the specification. By a static mixture we mean a probability measure on specifications with a measurable family of normalized waiting-time laws on \([0,\infty]\), including the mass at failure \(\infty\). In particular the probability assigned to each Borel event is measurable as a function of the specification. The mixing law is the same at every reference count \(k\). The probability of success before all \(k\) deadlines is
\[
 p_k=\E[e^{-kY}], \qquad Y=\mu T,\qquad e^{-k\infty}=0\quad(k>0).
\]
Thus all calculations may use \(Y\), rescaling a chain's rates by \(1/\mu\) before averaging. 

\begin{lemma}[First-return factors]\label{lem:factor}
Conditionally on a specification, the defective transform of \(Y\) is a nonnegative mixture of products of at most \(m\) factors
\begin{equation}\label{eq:factor}
 h(s)=\frac{1-r}{1+s/\lambda-B(s)},\qquad
 B(s)=\int_{[0,\infty)}e^{-su}\,\nu(du),\qquad r=B(0)<1.
\end{equation}
Here \(\lambda>0\) is a holding rate in dimensionless time, \(\nu\) is a finite nonnegative measure and the product weights sum to the probability of success. The remaining probability is a component concentrated at infinity.
\end{lemma}

\begin{proof}
Fix the specification, and let \(D\) be a set of forbidden states. Kill the chain if it enters \(D\). For a current state \(i\notin D\), write \(H_i^D(s)\) for the transform weighted by the event of eventual success. A state from which success has probability zero contributes nothing. Otherwise let \(\lambda\) be its total exit rate and \(P_{ij}\) the probabilities of destinations at departure. The initial holding time is independent of the destination and has transform \(1/(1+s/\lambda)\).

After departure, let \(B(s)\) be the defective transform of the excursion time to the first return to \(i\) before failure, success or killing. It excludes the initial holding time. Split success paths according to whether this return occurs. The strong Markov property is used at the first return. In the no-return case the rest of the path must avoid \(i\) as well as \(D\). Writing \(*\) for success gives
\[
 H_i^D(s)=\frac{B(s)H_i^D(s)+P_{i*}
 +\sum_j P_{ij}H_j^{D\cup\{i\}}(s)}{1+s/\lambda},
\]
where the sum is over nonterminal \(j\) outside \(D\cup\{i\}\). Killing leaves the original holding rate and destination probabilities in place. A finite successful route avoiding \(D\) contains a simple successful route. Following that simple route has positive probability, with no return to \(i\), so \(r<1\).

Solving the equation multiplies the bracket \(P_{i*}+\sum_j P_{ij}H_j^{D\cup\{i\}}(s)\) by \(h(s)/(1-r)\) with \(h\) as in \eqref{eq:factor}. Expanding this recursion adds each visited state to \(D\), so its successful terms follow simple paths. Each edge gives one normalized factor \(h\) and a nonnegative weight independent of \(s\). The factor depends on the current forbidden set \(D\), so the same state can contribute different factors in different path terms. Evaluating at \(s=0\), where each factor is one, gives the claimed total weight. Initial distributions are included by averaging over starts.
\end{proof}

\section{Private excursions and the finite-sample closure}\label{sec:closure}

Lemma~\ref{lem:factor} gives a product of return factors along each simple successful path. We show that the factors can be realized with private excursions that contribute no edges to a simple successful path. We then pass from finite chains to a compact description at specified sampling rates.

\begin{theorem}[Exact path-preserving replacement]\label{thm:private}
Every allowed waiting law with cap \(m\) is a static mixture of failure and serial chains of at most \(m\) stages. A stage has one forward exit and may have a private finite phase-type excursion that returns to the same stage. Conversely, every such mixture is an allowed law with cap \(m\).
\end{theorem}

\begin{proof}
Fix a specification and a positive-weight path term in Lemma~\ref{lem:factor}. At one stage with \(r>0\), the conditional duration of a successful return has transform \(B(s)/r\). We first realize this conditional duration by a finite chain. Let \(u_x\) be the probability of returning to the stage \(i\) from state \(x\) before entering the forbidden set or terminating. Set \(u_i=1\) and use \(u=0\) at competing terminal states. Keep states with \(u_x>0\). A jump with rate \(q_{xy}\) now has rate \(q_{xy}u_y/u_x\). The harmonic equation for \(u\) ensures that the total exit rate remains \(q_x\), so the holding law is unchanged. The new start distribution is the departure distribution reweighted by \(u\) and normalized by \(r\). Along a finite return path the successive \(u\) ratios telescope. The transformed probabilities of those paths sum to one, since they are the original successful return probabilities divided by \(r\). Hence absorption is certain and has the desired conditional duration.

Give the new stage holding rate \(\lambda\) and forward probability \(1-r\) at departure. With probability \(r\), enter an independent copy of the conditional return chain and reconnect its terminal to this stage. Its forward time transform is \((1-r)/(1+s/\lambda-B(s))\), by summing the repeated returns. If \(r=0\), use a single exponential hold. Put these stages in series with disjoint excursion copies. A simple successful path cannot enter an excursion, since making progress would require visiting its entry stage a second time. The path through the forward exits has precisely the original number of factors. Average over the original path weights, keeping the missing mass as failure. This lottery is part of static mixing, and adds no transition. The reverse inclusion follows from the same simple-path count.
\end{proof}

For distinct settings \(S=(s_1,\ldots,s_K)\) with \(0<s_1<\cdots<s_K\), let \(A_{m,S}=\{(\E e^{-s_jY})_{j=1}^K:\ Y\text{ is allowed under cap }m\}\). Here the \(s_j\) are arbitrary positive dimensionless settings, generalizing the integer reference counts. Let \(V_S\) be the closed convex cone generated by
\[
 (s_j)_j,\qquad (1)_j,\qquad (1-e^{-u s_j})_j\quad(u>0).
\]
These vectors represent drift, killing, and return excursions of fixed duration, respectively. Define
\[
 E_{m,S}=\left\{c\left(\prod_{i=1}^m(1+v_{i,j})^{-1}\right)_{j=1}^K:
       v_i\in V_S,\quad 0\le c\le1 \right\}.
\]
The factor \(c\) allows a mixture with failure.

\begin{theorem}[Finite sample closure]\label{thm:closure}
The set \(E_{m,S}\) is compact and
\[
 \operatorname{int}\operatorname{conv} E_{m,S}\subseteq A_{m,S}
 \subseteq \operatorname{conv} E_{m,S}=\overline{A_{m,S}}.
\]
For \(S=(1,\ldots,K)\), write \(1+v_j=b_j\) and \(b_0=1\). Then \(V_S\) consists exactly of vectors whose successive increments satisfy
\begin{equation}\label{eq:moments}
 b_j-b_{j-1}=\int_{[0,1]} x^{j-1}\,\sigma(dx),\qquad 1\le j\le K
\end{equation}
for some finite positive measure \(\sigma\).
\end{theorem}

\begin{proof}
Each normalized return factor in Lemma~\ref{lem:factor} has reciprocal
\[
 1+\beta s+\int(1-e^{-su})\,\Pi(du),
 \qquad \beta=\frac{1}{\lambda(1-r)},\quad \Pi=\frac{\nu}{1-r}.
\]
Its exponent values lie in \(V_S\). Pad with factors one to length \(m\). Every nonzero \(v\in V_S\) obeys \(v_1\le v_j\le(s_j/s_1)v_1\), by monotonicity and concavity of \(1-e^{-us}\) in \(s\), and by the same bounds on the other generators. The direction set \(V_S\cap\{v_1=1\}\) is compact. Parametrize each nonzero \(v\) by its direction and its scale \(v_1\in[0,\infty)\). When the scale tends to infinity, the factor tends to zero in every coordinate. Products including that factor are represented by \(c=0\). This gives a compact parametrization of \(E_{m,S}\). Its convex hull is compact by Carath\'eodory's theorem, so it contains also barycenters of arbitrary static mixtures.

For the reverse inclusion, any vector of the cone is approximable by a positive drift \(\beta(s_j)_j\) plus a finite sum of jump generators. Approximate an omitted or zero drift by adding positive drift, and approximate killing by a jump of long duration. Each deterministic positive duration is approximated by Erlang holds of the same mean. Normalize the weights of the resulting jump law to obtain a proper phase-type law with transform \(\widehat F\). If the total jump mass is \(M\), set \(r=M/(1+M)\) and \(\lambda=1/(\beta(1-r))\). The private excursion construction gives the transform \([1+\beta s+M(1-\widehat F(s))]^{-1}\). Use one such stage for each factor. Static mixtures with failure give the weighted products. This proves density of the achievable convex set in \(\operatorname{conv} E_{m,S}\). Around any interior point put a small simplex. Approximate its vertices by achievable vectors. The point stays inside their convex hull for sufficiently small perturbations, so it is achievable.

For integer settings, the increments of a jump generator are \((1-x)x^{j-1}\), with \(x=e^{-u}\). Drift and killing supply the atoms at 1 and 0. The moment curve is compact and its first coordinate is one. Its positive cone is therefore closed and its elements have finite atomic representations after rescaling. This proves \eqref{eq:moments}.
\end{proof}

For \(Z=e^{-Y}\), the weak closure of the waiting laws equals the closed convex hull of failure and products of at most \(m\) normalized geometrically infinitely divisible factors in the transform domain. Here a normalized factor is \((1+\psi(s))^{-1}\), with
\[
 \psi(s)=\beta s+\int_{(0,\infty)}(1-e^{-su})\,\Pi(du),\qquad
 \int(1\wedge u)\,\Pi(du)<\infty,\quad \beta\ge0 .
\]
The transform characterization is classical, including bounded exponents admitting an atom at zero \cite{Fujita,AlyBouzar}. For \(0<p\le1\), a geometric number with success probability \(p\) of independent waits with transform \(1/(1+p\psi(s))\) has transform \(1/(1+\psi(s))\), by summing its geometric series. This identity proves geometric infinite divisibility for the broader class, including bounded exponents. The finite-dimensional approximation above includes these factors as well. A killing constant can be incorporated by taking a failure weight and rescaling the exponent without that constant. For the weak-closure assertion, all finite positive moments of \(Z\) satisfy Theorem~\ref{thm:closure}, including those from the displayed factors. Conversely the finite-chain representations in Theorem~\ref{thm:private} are in this family. The equalities of finite moment closures imply equality of the two weakly closed convex sets, since polynomials are uniformly dense on \([0,1]\). This avoids assuming that each possible limiting factor has a finite-chain realization.

\section{Reduction for three consecutive settings}\label{sec:three}

For \(K=3\), put \(w=b_1-1\), \(v=b_2-b_1\) and \(z=b_3-b_2\). The moment conditions in \eqref{eq:moments} are exactly
\[
 w\ge v\ge z\ge0,\qquad v^2\le wz.
\]
Necessity follows from \(0\le x\le1\) and Cauchy--Schwarz. For \(v>0\), a mass \(v^2/z\) at \(z/v\) and the remaining mass at zero suffice. For \(v=0\), take all mass at zero.

\begin{lemma}[Convexity in logarithmic coordinates]\label{lem:log}
The three-setting factor set is convex in \(\ell_j=\log b_j\). For any \(K\ge3\), the larger set obtained by imposing nonnegative nonincreasing increments and each consecutive inequality
\[
 (b_{j+1}-b_j)^2\le (b_j-b_{j-1})(b_{j+2}-b_{j+1}),\qquad 1\le j\le K-2,
\]
is also convex in \((\ell_1,\ldots,\ell_K)\).
\end{lemma}

\begin{proof}
For \(w>0\), the domain of the first two log coordinates is convex because
\(\ell_1\le\ell_2\le\log(2e^{\ell_1}-1)\) and the right endpoint is concave. The lower bound on the third coordinate is \(\ell_3\ge G(\ell_1,\ell_2)\), where
\[
 G=\log\left(e^{\ell_2}
    +\frac{(e^{\ell_2}-e^{\ell_1})^2}{e^{\ell_1}-1}\right).
\]
See Appendix~\ref{app:hessian} for the signs proving convexity of \(G\). The additional ordering \(z\le v\) is the convex constraint
\(\log(e^{\ell_1}+e^{\ell_3})\le\ell_2+\log 2\). The closure includes the zero-increment case. For longer vectors, subtract \(\ell_{j-1}\) from the logs in each window beginning at \(b_{j-1}\), with \(b_0=1\). The normalized window begins at one and the three-coordinate argument applies to its consecutive determinant constraint. Each nonnegative increment requires \(\ell_{j-1}\le\ell_j\); each nonincreasing adjacent pair requires \(\log(e^{\ell_{j-1}}+e^{\ell_{j+1}})\le\ell_j+\log 2\). These are convex constraints by linearity and convexity of log-sum-exp. Taking intersections of these constraints and the linear preimages of the window constraints preserves convexity.
\end{proof}

The product of \(m\) three-setting factors can therefore be replaced by the \(m\)-th power of one factor, by averaging their log denominators. Padding factors are allowed. Consequently the three-setting closure is the convex hull of the vectors \( (q_1^m,q_2^m,q_3^m) \) in the following parametrization (the zero vector is included at \(u=0\)). Every point in the ordinary Euclidean interior of the convex hull of these vectors is attainable by Theorem~\ref{thm:closure}. Killing, zero drift and zero-duration padding may be closure devices. An individual boundary factor need not correspond to a finite chain. Define
\[
 \left(q_1,q_2,q_3\right)=
 \left(u,\frac{u}{1+(1-u)r},
 \frac{u}{1+(1-u)[r+r^2+\tau(r-r^2)]}\right),
 \qquad u,r,\tau\in[0,1].
\]
For an affine test with positive \(p_3\) coefficient and fixed \(u,r\), the maximum over \(\tau\) is attained at \(\tau=0\), reducing the test to a two-parameter box. For a longer setting list, Lemma~\ref{lem:log} provides an upper-bound domain by replacing the moment cone with the consecutive inequalities. If the tested triple contains counts \(1<k_2<k_3\), with first count one and positive coefficient on the last count, then the ratios of consecutive positive increments beyond \(k_2\) should be set equal to the last observed ratio. This minimizes \(b_{k_3}\), since the relaxed ratios must be nondecreasing. Degenerate zero increments follow by the same choice or by a limit. This gives the box method used below.

Four settings do not admit the same log-convexity argument. Take denominators \(a_k=1+100k\) and \(b_k=1+200(1-2^{-k})\) for \(0\le k\le4\), both from the cone. If \(c_k=(a_k^9 b_k)^{1/10}\) came from the cone, its increments \(d_j=c_j-c_{j-1}\) would satisfy
\[
 (d_1-d_2)(d_3-d_4)-(d_2-d_3)^2\ge0
\]
by Cauchy--Schwarz under the measure \((1-x)\sigma(dx)\). Bracketing the tenth roots by rational numbers gives a determinant between \(-0.184248705\) and \(-0.184248697\). Thus the log average leaves the four-setting factor set. The interval sign is checked in the support files.

\section{Sharp bounds from several deadlines}\label{sec:envelope}

Define, for \(x\in[0,1]\),
\[
 F_{m,k}(x)=\frac{x}{[k-(k-1)x^{1/m}]^m},
 \qquad R_k=p_k-F_{m,k}(p_1).
\]
The reference curve is the win probability of \(m\) serial exponential stages of equal rate, chosen to give \(p_1=x\).

\begin{theorem}[Joint deadline bounds]\label{thm:joint}
Under the model in Section~\ref{sec:path}, for every integer \(k\ge2\),
\begin{equation}\label{eq:joint}
 0\le R_k\le \binom{k}{2}R_2 .
\end{equation}
For each \(p_1\in(0,1)\) the lower bound is attained simultaneously for all \(k\). The coefficient \(\binom{k}{2}\) in the upper bound is optimal uniformly over the allowed mixtures.
\end{theorem}

\begin{proof}
The key accounting is that three operations preserve the first sample or its mean: removal of return excursions, equalization of the exponential holds and averaging over components. Each operation contributes a nonnegative decrease at setting \(k\) bounded by a common factor times its decrease at setting two. Write \(c_k=\binom{k}{2}\) and \(f_k(x)=x/[k-(k-1)x]\). Use Lemma~\ref{lem:factor} and pad each product to length \(m\) with factors identically one.

\emph{Remove the returning excursions at fixed first sample.}
For one factor \(h\) let \(x=h(1)\). The difference of the reciprocals of the serial exponential factor and the actual factor is
\[
 \frac{1}{f_k(x)}-\frac{1}{h(k)}
 =\frac1{1-r}\int [(k-1)-kz+z^k]\,\nu(du),
 \qquad z=e^{-u}.
\]
The bracket equals \((1-z)^2\sum_{\ell=0}^{k-2}(k-1-\ell)z^\ell\). It lies between zero and \(c_k(1-z)^2\). For \(k=2\) it is \((1-z)^2\). Hence the difference at \(k\) of the reciprocals is nonnegative and at most \(c_k\) times the difference at two. The difference \(h(k)-f_k(x)\) multiplies the reciprocal difference by \(h(k)f_k(x)\), which is nonincreasing in \(k\). Thus the same comparison holds for the transform difference. Replace the factors in the product one at a time in a fixed order. Each change is multiplied by the other nonnegative factors, also nonincreasing in \(k\). Summation gives the comparison for the product. The padding factors make zero contribution to the changes.

\emph{Equalize the first samples at fixed product.}
Write \(D_k(t)=k-(k-1)t\). Replacing two first samples \(x,y>0\) by two copies of \(v=\sqrt{xy}\) preserves their first product. At setting \(k\), the decrease of their product is
\[
 f_k(x)f_k(y)-f_k(v)^2
 =\frac{xy\,k(k-1)(x+y-2v)}
        {D_k(x)D_k(y)D_k(v)^2}.
\]
It is nonnegative and at most \(c_k\) times the corresponding decrease at two, since every denominator factor is nondecreasing in \(k\). Products with the other factors preserve this comparison. Repeatedly average the largest and smallest logarithms of the first samples. Their mean is unchanged and the sum of squared deviations from that mean drops by half the squared range at each averaging. The range therefore tends to zero. At the limit the product at setting \(k\) is \(F_{m,k}(X)\) for \(X\) the original first product. Summing the decreases gives the same coefficient \(c_k\). When \(m=1\) no averaging is needed.

\emph{Average over paths and specifications.}
Include failure as the zero vector and let \(X\) now be the first sample of a random component. Then \(p_1=\E X\). On \(0<x<1\),
\[
 F_{m,k}'(x)=\frac{k}{D_k(x^{1/m})^{m+1}},\qquad
 F_{m,k}''(x)=\frac{m+1}{m}
  \frac{k(k-1)x^{1/m-1}}{D_k(x^{1/m})^{m+2}}.
\]
Since \(D_k\ge D_2\) for \(k\ge2\), both \(F_{m,k}\) and \(c_k F_{m,2}-F_{m,k}\) are convex, also at the endpoints by continuity. Their Jensen inequalities give
\[
 0\le \E F_{m,k}(X)-F_{m,k}(\E X)
 \le c_k\{\E F_{m,2}(X)-F_{m,2}(\E X)\}.
\]
Adding the two changes within the products to this change from averaging proves \eqref{eq:joint}.

For the lower bound, choose the \(m\) holding rates all equal to \(x^{1/m}/(1-x^{1/m})\) in dimensionless units. For optimality of \(c_k\), mix equally two such chains with first probabilities \(1-\delta\) and \(1-2\delta\). The only change arises from averaging. The corresponding Jensen gap is \(F_{m,k}''(1)\delta^2/8+o(\delta^2)\) as \(\delta\downarrow0\). The ratio of this gap to the one at \(k=2\) tends to \(k(k-1)/2\).
\end{proof}

For \(k=3\) the joint condition reads
\[
 p_3-3p_2+G(p_1)\le0,\qquad G=3F_{m,2}-F_{m,3}.
\]
Since \(G\) is convex, every tangent line to \(G\) gives an affine necessary condition on the three win probabilities. A linear contrast is convenient when all measured probabilities have error bars.

\section{Finite separation for every fixed path bound}\label{sec:separate}

Consider the following harmonic waiting density
\begin{equation}\label{eq:target}
 w(t)=e^{-t/2}(1-\cos(t/2)),\qquad
 L(s)=\frac{1}{1+4s+6s^2+4s^3},\quad t>0.
\end{equation}
Integrating the difference of the decaying exponential and the decaying cosine gives \(L\), with \(L(0)=1\). For a fluorescence interpretation, the ideal no-emission amplitudes can be written as real variables \(g,b\) in units of the inverse spontaneous decay rate. They obey \(\dot g=-\Omega b/2\), \(\dot b=\Omega g/2-b/2\), with \((g,b)=(1,0)\) at reset. For \(\Omega=1/\sqrt2\), \(b=\sqrt2 e^{-t/4}\sin(t/4)\). The first-emission density \(b^2\) is \(w\). See \cite{Arnoldus} for the waiting-time framework. Its isolated zero at \(4\pi\) and its positive density at \(2\pi\) will suffice. An isolated zero alone would not distinguish weak limits of laws having strictly positive densities.

\begin{theorem}[Finite separation]\label{thm:sep}
For each integer \(m\ge1\) and any fixed \(a>0\), there exist a finite integer \(K\), real coefficients \(\alpha_0,\ldots,\alpha_K\) and \(\Delta>0\) such that
\[
 \alpha_0+\sum_{k=1}^K\alpha_k p_k\le0,\qquad
 \alpha_0+\sum_{k=1}^K\alpha_k L(ka)\ge\Delta
\]
for every allowed mixture with simple successful paths of length at most \(m\). In particular the exclusion holds with some strictly positive simultaneous error tolerance.
\end{theorem}

\begin{proof}
We first bound the probability of a neighborhood of \(t\) by that of a neighborhood of \(2t\), uniformly over all chains and rates with the path bound.

For a factor \eqref{eq:factor}, use the representation
\[
 h(s)=\frac1{1+\psi(s)},\qquad
 \psi(s)=\frac{s/\lambda+\int(1-e^{-su})\nu(du)}{1-r}.
\]
This is the transform of a drift plus a compound Poisson sum, evaluated at an independent unit exponential time. Indeed, at a fixed operational time \(v\) take drift \(v/[\lambda(1-r)]\) and Poisson count of mean \(vr/(1-r)\) with jump law \(\nu/r\) if \(r>0\). When \(r=0\) use the drift alone. The transform given \(v\) is \(\exp[-v\psi(s)]\), which integrates to \(h(s)\). A padding factor uses zero drift and zero jumps.

\paragraph{Operational-time likelihood.} Fix a successful path component with law \(H\). Realize its \(m\) factors with independent operational times \(V_i\) having density \(e^{-v}\) on \(v>0\). Summing two independent draws from this same component replaces each \(V_i\) by a sum of two independent unit exponentials. Given their sum, the resulting compound Poisson counts and drift have the original conditional law at that summed time. The operational time density changes from \(e^{-v}\) to the Gamma\((2,1)\) density \(ve^{-v}\). The ratio is \(v\) for each factor, so the product of the \(m\) ratios is the likelihood weight in the middle expression below. This provides the uniform bound even when returns make the number of actual jumps arbitrarily large. Thus for a bounded interval \(I\subset(0,\infty)\) and \(J=I+I\),
\[
 H(I)^2\le (H*H)(J)
 = \E\!\left[\mathbf 1_{\{Y\in J\}}\prod_{i=1}^m V_i\right]
 \le 24^{m/4}H(J)^{3/4}.
\]
The last step is H\"older's inequality and \(\E[V_i^4]=24\). The failure component also satisfies the same inequality because neither interval contains infinity. Average using Jensen for the square and for the concave power \(3/4\). If \(M\) denotes the whole law of \(Y\), this gives
\begin{equation}\label{eq:interval}
 M(I)^2\le 24^{m/4}M(I+I)^{3/4}.
\end{equation}
The independent copies in this calculation are taken within a path component. Mixing is performed only after bounding that component.

For the target \(Y=aT\) in \eqref{eq:target}, choose \(I=a[2\pi-d,2\pi+d]\). As \(d\downarrow0\), its mass is bounded below by a positive constant times \(d\), from continuity and positivity at \(2\pi\). The mass of \(I+I=a[4\pi-2d,4\pi+2d]\) is bounded above by a finite constant times \(d^3\), from \(1-\cos(u/2)\le u^2/8\). For small enough positive \(d\), the left side of \eqref{eq:interval} is bounded below by a constant times \(d^2\) and the right side above by a constant times \(d^{9/4}\). This gives a strict violation.

To obtain a finite test, put \(Z=e^{-Y}\in[0,1]\), including zero on failure. Denote the images of \(I,J\) by \(I_Z,J_Z\). Choose continuous functions \(0\le l\le{\bf1}_{I_Z}\) and \({\bf1}_{J_Z}\le u\le1\), using short linear ramps near the endpoints. The target assigns zero mass to the endpoints, so the ramps can preserve the strict violation. If needed, replace \(u\) by \(\max(u,\eta)\) for sufficiently small \(\eta>0\); strictness persists by continuity. Now \(x_*=\E_*l\) and \(y_*=\E_*u>0\). For every allowed law,
\[
 g(\E l,\E u)\le0,\qquad g(x,y)=x^2-24^{m/4}y^{3/4}.
\]
The affine tangent to this convex function at \((x_*,y_*)\) is positive there and nonpositive on each allowed pair. It is the expectation of a continuous function of \(Z\). Approximate this function uniformly by a polynomial within one third of its target gap. Subtract that error as a constant to retain a nonpositive bound for every allowed law and a strict positive gap at the target. The expected monomials \(Z^k\) are exactly \(p_k\), with constant term one, which proves the result.
\end{proof}

Proposition~\ref{prop:densityzero} below extends this separation to targets whose density is locally positive at some time and decays sufficiently rapidly near twice that time, under the stated local regularity assumptions.

\section{Exact matching when the path bound is free}\label{sec:fit}

The previous theorem fixes \(m\) before choosing the observations. We now fix the observations first. This gives a different conclusion even if a fitting model must start in one prescribed state and record success through one transition.

\begin{theorem}[Exact finite matching]\label{thm:fit}
Let \(s_1,\ldots,s_d>0\) be distinct. Let \(T_*\) be a probability law on \((0,\infty)\) whose support contains an interval of positive length. There is a finite acyclic continuous-time Markov chain starting at a deterministic state, with one success transition and certain absorption, whose success time \(T\) satisfies
\[
 \E e^{-s_j T}=\E e^{-s_j T_*}\qquad(1\le j\le d).
\]
In particular the law \eqref{eq:target} has an exact fit at every prescribed finite list of positive sampling rates.
\end{theorem}

\begin{proof}
For \(t>0\) write \(c(t)=(e^{-s_1t},\ldots,e^{-s_dt})\), and set \(p=\E c(T_*)\). For any nonzero \(u\in\mathbb R^d\) the function \(u\cdot(c(t)-p)\) cannot vanish on an interval. Indeed it is real analytic, and if it vanished everywhere, taking \(t\to\infty\) removes the constant and successive multiplication by the slowest remaining exponential shows each coefficient is zero. Since its expectation is zero, it takes a positive value at some \(t>0\). Otherwise continuity and the support condition would force it to vanish on the support interval.

For each unit \(u\) choose an open neighborhood on which one such \(t\) gives a strictly positive dot product. A finite subcover of the unit sphere supplies times \(t_1,\ldots,t_b\) for which
\[
 \min_{\|u\|=1}\,\max_{1\le i\le b} u\cdot(c(t_i)-p)>0.
\]
The minimum is positive by continuity and compactness. Thus \(p\) lies in the interior of the convex hull of those vectors, and sufficiently small independent perturbations of all the vectors preserve that property.

For each \(t_i\), approximate its fixed delay by a sum of \(n\) independent exponential holds of rate \(n/t_i\). The mean is \(t_i\) and the variance tends to zero. Include a common initial hold and a common final hold of a sufficiently large finite rate. Each resulting vector of \(d\) transforms is as close as desired to \(c(t_i)\), since the initial and final factors tend to one as their rates increase. The original \(p\) is a convex combination of the perturbed vectors. Use its exact coefficients as the routing probabilities upon departure from the initial state. Each route has its own serial states and all routes enter the same final state. The last departure from that state is the sole success transition. The total initial rate is the common initial rate, with individual outgoing rates in the chosen proportions. This realizes the equality exactly.
\end{proof}

This proof uses approximation to place \(p\) in a finite convex hull. The resulting fit is exact because the subsequent combination uses exact weights. The chain is allowed to grow with the list of samples.

\section{Worked examples}\label{sec:applications}

\subsection{A three-deadline contrast}

For the target \eqref{eq:target}, take \(a=1/16\) and compare with \(m=4\). The target probabilities at \(a,2a,3a\) are
\[
 (p_1,p_2,p_3)=(1024/1305,\ 128/205,\ 1024/2035).
\]
Both individual inequalities \(p_k\ge F_{4,k}(p_1)\) hold for \(k=2,3\). The joint inequality excludes the vector. To see this with a rational contrast, set \(E_j=(1+ja)^{-4}\) and
\[
 b=6(17/18)^5-3(17/19)^5 .
\]
The tangent at \(E_1\) to \(3F_{4,2}-F_{4,3}\) implies
\[
 W=(p_3-E_3)-3(p_2-E_2)+b(p_1-E_1)\le0 .
\]
Substitution of the target gives \(W>53/10^6\). The coefficient sum \(4+b\) shows that absolute errors of at most \(7/10^6\) in each coordinate still leave \(W>0\). The three comparisons need a common reference scale. This example isolates the effect of the joint bound and requires stringent experimental precision.

\subsection{Certified tests with three settings}\label{sec:cert}

For integer settings through \(K\), relax the moment conditions to
\[
 d_j\ge d_{j+1}\ge0,\qquad d_{j+1}^2\le d_jd_{j+2}.
\]
These constraints hold for every moment vector. They define a convex set in the log denominators. For the three-increment conditions, subtract \(\ell_{j-1}\) from the log coordinates in the window and use the same convex set as in Lemma~\ref{lem:log}. This rescaling preserves the homogeneous inequalities. For each adjacent order constraint use the log-sum-exp inequality from the same proof. Thus averaging log denominators still gives a single factor raised to power \(m\) in this relaxation.

For a contrast on \(1,k_2,k_3\) with positive last coefficient, set \(u=(1+d_1)^{-1}\). With \(d_1>0\), the successive nonzero increment ratios satisfy \(0\le r_1\le r_2\le\cdots\le1\), on a positive prefix. If an increment vanishes, every later increment vanishes by nonincreasing order. Such a tail is represented by a zero ratio followed by zeros where permitted (the consecutive determinant condition precludes a vanishing increment immediately after two positive increments). If \(d_1=0\), all increments vanish and all reciprocals equal one. For fixed ratios through \(r_{k_2-1}\), the last term of the contrast is maximal when all subsequent ratios equal \(r_{k_2-1}\). The other two terms are then unchanged. The reciprocal denominators are
\[
 q_k=\frac{u}{1+(1-u)\sum_{i=1}^{k-1}r_1\cdots r_i}.
\]
For \(k_2=2\) use \(r_1\in[0,1]\). For \(k_2=3\) put \(r_1=y_1y_2,\ r_2=y_2\) with \(y_1,y_2\in[0,1]\). These parametrizations cover the reduced domain, including boundaries by continuity.

Table~\ref{tab:tests} gives contrasts \(\alpha\cdot p\le\theta\) valid for cap four. For a fixed row, \(\Phi=\sum_i\alpha_i q_{k_i}^4\) is bounded above by \(\theta\) on the corresponding box. The certificate recursively bisects boxes. Each leaf has either a termwise bound from the monotonicity of \(q_k\) in each box coordinate or an upper bound from \(\Phi\) at the midpoint plus the sum of half-widths times interval bounds for the absolute partial derivatives. The companion \nolinkurl{certificates/fable_checks.mjs} gives all coefficients and performs the exact checks. The independent checker \nolinkurl{certificates/independent_bounds.mjs} checks coverage using outward-rounded intervals with integer endpoints. Since \(\theta>0\), the bounds include failure and all mixtures. The last column is rounded down from the excess at \(L(ka)\). The coefficient \(\ell^1\) norm is one in each row, so errors of at most the displayed tolerance per probability still give a violation.

\begin{table}[htbp]
\centering\small
\begin{tabular}{llrrr}
\toprule
Settings & \(a\) & \(10^6\alpha\) & \(10^{12}\theta\) & Tolerance\\
\midrule
\(1,2,3\) & \(1/16\) & \((361237,-452974,185789)\) & 94090438297 & \(1.83\times10^{-5}\)\\
\(1,2,3\) & \(4/25\) & \((282712,-475127,242161)\) & 50112728854 & \(7.83\times10^{-5}\)\\
\(1,2,3\) & \(1/4\) & \((231943,-485875,282182)\) & 29118240371 & \(1.86\times10^{-7}\)\\
\(1,3,8\) & \(11/125\) & \((464668,-406710,128622)\) & 187540241001 & \(1.638\times10^{-4}\)\\
\bottomrule
\end{tabular}
\caption{Certified cap-four contrasts for the target~\eqref{eq:target}.}
\label{tab:tests}
\end{table}

At \(a=4/25\), an explicit rational mixture of two Erlang-four vectors and one single-atom excursion vector is within \(7.8353\times10^{-5}\) in supremum norm of the target. The exact vector and weights are in \nolinkurl{certificates/fable_fast_remainder.mjs} and the full Fable checker. The distance from the target to the closed admissible set bounds the robustness of any contrast, so the unrounded certified tolerance in that row is within \(0.03\%\) of optimal.

\subsection{When the first three settings cannot separate}

\begin{proposition}[Certified matching on a continuum of rates]\label{prop:covers}
For each \(a>0\), there is a mixture for which the target triple \((L(a),L(2a),L(3a))\) is attained using three Erlang-five chains and outright failure. For every \(a\ge 27/100\), there is such a mixture with Erlang-four chains. The supremum of \(a\) at which these three settings separate the cap-four class lies in \((1/4,27/100)\).
\end{proposition}
\begin{proof}
On each interval of a rational cover, prescribe stage means \(x_i>0\) in dimensionless time (each Erlang component has simple-path cap \(m\)) and solve the affine system with columns \((1,(1+x_i)^{-m},(1+2x_i)^{-m},(1+3x_i)^{-m})^{\mathsf T}\) and the failure column \((1,0,0,0)^{\mathsf T}\). The right side is \((1,L(a),L(2a),L(3a))^{\mathsf T}\). For cap five, the first piece is \(0<a\le 3/20\), with \(x=(a/25,4a/5,a)\). There are eighteen further bounded pieces through \(a=64\) with fixed rational means. The final piece uses \(x=(83/256,2,8933/4096)\). The cap-four cover has sixteen pieces starting at \(27/100\), each with fixed rational means, including a mean \(2^{-30}\).

For example, the first cap-four interval is \([27/100,144389/524288]\), with means
\[
 (2^{-30},4563053/16777216,4652007/16777216).
\]
The files in \texttt{certificates/} named \nolinkurl{fable_checks.mjs} and \nolinkurl{independent_covers.mjs} list and verify the cover. Use the last three rows to solve for the three success weights. Multiply the rows of this system by common positive denominators, then form its determinant and the three Cramer numerators. The failure numerator is the determinant minus their sum. For a nonsingular system, each of the three numerators and the failure numerator must have the same strict sign as the determinant. With columns in the listed order and positive row multipliers, all five signs are negative on the first cap-four interval. At zero remove common powers of \(a\) when certifying signs. On the infinite piece use \(a=1/z\), clearing denominators by positive factors. On each finite interval, coefficients in the Bernstein basis certify the sign when all coefficients have the required sign. Bisection and exact rational arithmetic verify this for all the polynomials. Determinants are nonzero and weights are positive at finite \(a\) in the asserted ranges. This proves exact realization, since all participating Erlang means are positive. At \(27/100\) the target is interior to a full-dimensional fitting simplex, so matching persists immediately below that point. A strict contrast at \(1/4\) persists immediately above it. This proves the supremum statement without assuming the set of separable rates is an interval.
\end{proof}

The first assertion applies to all caps at least five and rules out any discriminator using just those three exact probabilities for this target. The mixture may depend on \(a\). It leaves open other triples and the minimum grid size for general caps. Finite separation in Theorem~\ref{thm:sep} allows the grid to depend on the cap. Additional exact Erlang mixtures match \(K=5,6,7\) consecutive settings at caps \(6,7,8\), respectively, for each \(a\in\{1/16,1/8,1/4,1/2,1\}\). The support includes the earlier caps \(6,9,12\) and further fits for \(K=3,4,8\) on those five rates. These are finite-grid upper bounds for the required cap, with no minimality assertion.

\subsection{A double quantum dot}\label{sec:dot}

Utsumi et al.\ model three charge configurations \(L,R,D\) by a finite rate matrix \cite[Eq.~(8), Sec.~II, pp.~125331-3--4; arXiv:0908.0229v1, Eq.~(6)]{Utsumi}. It acts on a column of probabilities, so \(\Gamma_{ij}\) is the rate from \(j\) to \(i\). The rates reported alongside the \(V_S=300\,\mu\mathrm V\) data yield the following row-origin table in \(\mathrm{ms}^{-1}\).

\begin{center}
\begin{tabular}{crrr}
\toprule
From / to & \(L\) & \(R\) & \(D\) \\
\midrule
\(L\) & --- & \(1.8\) & \(1.0\)\\
\(R\) & \(1.7\) & --- & \(4.0\)\\
\(D\) & \(1.5\) & \(0.3\) & ---\\
\bottomrule
\end{tabular}
\end{center}

Consider two separate proposed verdicts with the same deterministic starting state \(L\). In each case stop at the first occurrence of the indicated marked transition. The other transitions continue at the tabulated rates. Let \(s\ge0\) denote the numerical deadline rate in inverse milliseconds and \(h_i(s)\) the win transform when starting in state \(i\).

\paragraph{Verdict A: first \(D\to R\) jump.}
The original three-state model has a simple successful route \(L\to R\to D\to *\) and no longer simple route. The backward equations are
\[
 \begin{pmatrix}
 s+2.8 & -1.8 & -1\\
 -1.7 & s+5.7 & -4\\
 -1.5 & 0 & s+1.8
 \end{pmatrix}
 \begin{pmatrix}h_L\\h_R\\h_D\end{pmatrix}
 =\begin{pmatrix}0\\0\\0.3\end{pmatrix}.
\]
The diagonal entries include the full holding rates, including the marked jump. Solving gives
\[
 H_A(s)=h_L(s)=\frac{0.3s+3.87}{s^3+10.3s^2+26.7s+3.87}.
\]
At reference rate \(\mu=32\,\mathrm{ms}^{-1}\), the two samples are
\[
 p_1=\frac{449}{1472449},\qquad p_2=\frac{2307}{30604547},
 \qquad 4p_2-p_1=-\frac{153682231}{45063634625603}<0.
\]
For cap two, Theorem~\ref{thm:joint} gives \(p_2\ge p_1/(2-\sqrt{p_1})^2\ge p_1/4\). This excludes every model of the stated class with cap at most two. The original graph realizes the law with cap three, so its minimum simple successful path cap is exactly three. The absolute gap \(F_{2,2}(p_1)-p_2\) at this rate is about \(2.2\times10^{-6}\), illustrating the precision a corresponding test would demand. These rates are used for a mathematical discrimination calculation.

\paragraph{Verdict B: first \(R\to D\) jump.}
Now the marked transition has rate \(4\). The backward equations become
\[
 \begin{pmatrix}
 s+2.8 & -1.8 & -1\\
 -1.7 & s+5.7 & 0\\
 -1.5 & -0.3 & s+1.8
 \end{pmatrix}
 \begin{pmatrix}h_L\\h_R\\h_D\end{pmatrix}
 =\begin{pmatrix}0\\4\\0\end{pmatrix}.
\]
Here
\[
 H_B(s)=\frac{7.2s+14.16}{D_B(s)},\qquad
 D_B(s)=s^3+10.3s^2+26.7s+14.16.
\]
At \(\mu=1\,\mathrm{ms}^{-1}\), the samples \(p_1=267/652\), \(p_2=34/139\) violate the cap-one inequality \(p_2\ge p_1/(2-p_1)=267/1037\).

A cap-two graph realizes the \emph{complete} law for verdict B. The polynomial satisfies \(D_B(-3)=-6/25\) and \(D_B(-4)=204/25\), so choose a root \(-d\) with \(3<d<4\). Set \(B=10.3-d\), \(C=14.16/d\) and define
\[
 \alpha=7.2/d,\qquad \delta=59/30,\qquad \gamma=B-\alpha-\delta.
\]
They are positive: \(\gamma>6.3-2.4-59/30>0\). Start in \(X\), advance to \(F\) at rate \(\alpha\) or take a private excursion \(X\to Y\to X\) at rates \(\gamma,\delta\), and from \(F\) jump to success at rate \(d\). The forward-stage transform times the final exponential factor is
\[
 \frac{\alpha(s+\delta)}{s^2+(\alpha+\gamma+\delta)s+\alpha\delta}
 \frac{d}{s+d}=H_B(s).
\]
Indeed, \(\alpha\delta=C\) and \((s+d)(s^2+Bs+C)=D_B(s)\). The only simple successful route is \(X\to F\to *\), and success is certain. By uniqueness of Laplace transforms the verdict-time laws agree at all times. Thus the minimum simple-path cap for verdict B is exactly two. The cubic denominator of \(H_B\) has no common factor with its numerator (its value at \(-59/30\) is nonzero), so a single finite phase-type representation still needs at least three transient states. Equivalence of waiting laws can occur between different Markov representations \cite{Lindqvist}. The two marks illustrate why the verdict matters to the path cap, even with identical underlying transition estimates.

The source reports backaction of its charge detector and assesses finite bandwidth for its own rate-estimation protocol. The indicated reference rates, particularly for verdict A, do not constitute a demonstrated timing measurement. A separate calibration of missed visits, delayed detections and entry preparation would be needed, and a Markov description of three observed charge levels requires assumptions about hidden states. These calculations concern the reported rounded rate model and its proposed first-marked-jump waits, rather than measured deadline outcomes.

\section{Convex order and delayed deadlines}\label{sec:headstart}

The preceding coordinate inequalities have a common distributional explanation. At a matched first probability, the variable \(Z=e^{-Y}\), including zero on failure, is at least as dispersed in convex order as that of an equal-rate serial chain. This strengthens the separate tests and permits a particularly simple additional measurement. Let \(\xi\) be an independent unit exponential and set
\[
 q_\tau=\Pp(Y\le \tau+\xi),\qquad \tau\ge0.
\]
In physical units this is a deterministic delay \(\tau/\mu\) followed by an independent exponential of rate \(\mu\). The same trial specification and reference normalization must govern both \(p_1\) and \(q_\tau\).

\begin{theorem}[Convex order at a fixed first sample]\label{thm:convexorder}
Let \(0<p_1<1\) and let \(Y_E\) be an \(m\)-stage Erlang wait with rate \(\theta=p_1^{1/m}/(1-p_1^{1/m})\). For every continuous convex function \(\Phi:[0,1]\to\mathbb R\),
\[
 \E\Phi(e^{-Y})\ge \E\Phi(e^{-Y_E}).
\]
Equivalently, \(q_\tau\le G_{m,\tau}(p_1)\) for every \(\tau\ge0\), where \(G_{m,\tau}(x)=\Pp(Y_E(x)\le\tau+\xi)\). With \(P_j(v)=\sum_{l=0}^j v^l/l!\),
\begin{equation}\label{eq:headstart}
 G_{m,\tau}(x)=1-e^{-\theta\tau}P_{m-1}(\theta\tau)
      +x e^{-\theta\tau}P_{m-1}((1+\theta)\tau),\quad
 \theta=\frac{x^{1/m}}{1-x^{1/m}}.
\end{equation}
This function extends continuously and concavely to \([0,1]\), with values zero and one at the endpoints. In particular, the difference curve has a completely monotone Laplace transform
\begin{equation}\label{eq:divgap}
 \rho(s)=\frac{L_Y(s)-F_{m,s}(p_1)}{s(s-1)}
 =\int_0^\infty e^{-s\tau}[G_{m,\tau}(p_1)-q_\tau]\,d\tau,
\end{equation}
where \(L_Y(s)=\E e^{-sY}\) for \(s>0\), \(F_{m,s}\) is defined by the formula in Section~\ref{sec:envelope} with real \(s>0\), and the quotient at \(s=1\) is interpreted by continuity.
\end{theorem}

\begin{proof}
First apply Lemma~\ref{lem:factor} and pad each successful path component to length \(m\) with zero-time factors. Its factors have the form \((1+\psi_i(s))^{-1}\); the compound-Poisson representation used in Theorem~\ref{thm:sep} realizes its time as a sum of independent drift and jump processes evaluated at independent unit exponential times \(V_i\). Given the vector \(V\), the conditional expectation of \(Z\) equals \(\exp(-\sum_i \psi_i(1)V_i)\). By conditional Jensen, replacing the component with this serial exponential product decreases every convex expectation and preserves its mean. Put \(x_i=(1+\psi_i(1))^{-1}\), so that the component's first sample is \(x=\prod_i x_i\).

For a deterministic time \(y\), the delayed-deadline score is \(e^{-(y-\tau)_+}\), zero on failure. Direct integration, splitting at \(\tau=y\), gives
\[
 \int_0^\infty e^{-s\tau}e^{-(y-\tau)_+}\,d\tau
 =\frac{e^{-y}}{s-1}-\frac{e^{-sy}}{s(s-1)}\qquad(s>0,\ s\ne1).
\]
Averaging is justified by boundedness of the score. Thus for any two laws with the same first sample, the Laplace transform of the difference of their delayed-deadline scores is the negative of their transform difference divided by \(s(s-1)\).

\paragraph{Pair equalization.} In the serial law replace two samples \(u,v>0\) by two copies of \(w=\sqrt{uv}\), preserving the first sample. Write \(d_s(t)=t+s(1-t)\) and \(f_s(t)=t/d_s(t)\). Expanding the two products gives
\[
 \frac{f_s(u)f_s(v)-f_s(w)^2}{s(s-1)}
 =\frac{uv(\sqrt u-\sqrt v)^2}{d_s(u)d_s(v)d_s(w)^2}.
\]
The remaining factors \(f_s(x_i)\) multiply this identity. Every reciprocal \(1/d_s(t)\), \(0<t\le1\), is the Laplace transform of a finite positive measure: for \(t<1\) its measure has density \(e^{-t r/(1-t)}/(1-t)\) on \(r\ge0\); for \(t=1\) it is the unit atom at zero. Hence the right side, with the remaining factors, is the transform of a finite positive convolution measure. It also equals the transform of the continuous bounded function of \(\tau\) given by the after-minus-before difference of delayed-deadline scores. These transforms uniquely determine the measures: multiply both measures by \(e^{-\tau}\), push forward under \(r=e^{-\tau}\), and compare all nonnegative integer moments, including the zeroth. Polynomial density on \([0,1]\) gives equality of the finite measures. Continuity of the after-minus-before difference therefore makes it nonnegative at every \(\tau\).

Iterate this replacement at the largest and smallest \(\log x_i\). Their mean \(c=(\log x)/m\) is preserved, and their squared deviations from \(c\) decrease by half the squared range. The sum of squared deviations is at most \(m\) times that squared range, so at each step it decreases by a factor of at least \(1/(2m)\) of its current value. Thus all samples converge to \(x^{1/m}\). Serial waits can be coupled by the same independent unit exponentials, with times \((1/x_i-1)V_i\); bounded convergence applies to their scores. The delayed-deadline probability of a successful path component is therefore at most that of the equal-rate component with the same first sample. The conditional Jensen step uses the fact that \(z\mapsto \min(1,e^\tau z)\) is concave on \([0,1]\).

For the equal-rate component, integration of its Erlang density over \([0,\tau]\) and of \(e^{\tau-y}\) over \((\tau,\infty)\) gives \eqref{eq:headstart}. To establish concavity directly, parameterize by \(\theta>0\) with \(x=(\theta/(1+\theta))^m\). Differentiating the finite sums and using \(dx/d\theta=m\theta^{m-1}/(1+\theta)^{m+1}\) yields
\[
 \frac{dG_{m,\tau}}{dx}=e^{-\theta\tau}P_m((1+\theta)\tau),\qquad
 \frac{d}{d\theta}\frac{dG_{m,\tau}}{dx}
 =-\tau e^{-\theta\tau}\frac{((1+\theta)\tau)^m}{m!}\le0.
\]
The endpoint limits follow from \eqref{eq:headstart}, or from the coupled Erlang waits as the rate tends to zero or infinity. This proves monotonicity and concavity on the closed interval. Failure has \(x=q_\tau=0\); Jensen's inequality handles every static mixture and the component weights in Lemma~\ref{lem:factor}.

Finally, \(e^{-(y-\tau)_+}=e^\tau\min(e^{-\tau},e^{-y})\). For variables in \([0,1]\) of equal mean, comparison of all these truncated linear functions is equivalent to convex order. Indeed, continuous convex functions are uniform limits of convex piecewise-linear interpolants, each a sum of an affine function and nonnegative multiples of \((z-c)_+\). This also gives the converse. Identity \eqref{eq:divgap} is the preceding transform calculation with equal first samples. Its integrand is nonnegative, bounded and continuous, so differentiation under the integral on compact subsets of \(s>0\) gives complete monotonicity. The converse follows from the positive-measure Laplace representation of a completely monotone function and the same tilted moment uniqueness argument.
\end{proof}

Taking \(\Phi(z)=z^k\) and \(\Phi(z)=\binom{k}{2}z^2-z^k\), both convex for integer \(k\ge2\), recovers Theorem~\ref{thm:joint}'s inequalities. The equality and sharpness in that theorem still follow from its original proof.

\begin{proposition}[Two-sided joint excess comparison]\label{prop:twosided}
For integers \(2\le j<k\), the residuals \(R_j,R_k\) defined in Section~\ref{sec:envelope} satisfy
\[
 \frac{k-1}{j-1}\left(\frac{j}{k}\right)^{m+1}R_j
 \le R_k\le \frac{k(k-1)}{j(j-1)}R_j.
\]
Both constants are sharp uniformly over mixtures.
\end{proposition}
\begin{proof}
The upper bound follows from \(\rho(k)\le\rho(j)\). For the lower bound, decompose the difference in \eqref{eq:divgap} into excursion-removal, pair-equalization and mixture Jensen differences, as in the proof of Theorem~\ref{thm:joint}. For real \(s>0\), each divided gap is a positive sum, integral or limit of products of \(m+2\) functions \(b(s)\) for which \(s b(s)\) is nondecreasing. To see this for excursion removal, set \(z=e^{-u}\). The divided reciprocal gap uses
\[
 b_z(s)=\frac{(s-1)-sz+z^s}{s(s-1)}=\int_z^1(t-z)t^{s-2}\,dt.
\]
Here \(s b_z(s)=\E[(1-z/U^{1/s})_+]\) for \(U\) uniform on \((0,1)\), hence is nondecreasing. The other factors are the two stage transforms and the \(m-1\) unchanged transforms. For a normalized return factor \(h=1/(1+\psi)\), \(s h(s)\) is nondecreasing by concavity of \(\psi\) and \(\psi(0)=0\). For \(1/d_s(t)\) or \(f_s(t)\) the same property follows directly from the positive affine denominator. The pair formula in the preceding proof has four inverse denominators and \(m-2\) unchanged factors. These totals are \(1+2+(m-1)=m+2\) for excursion removal and \(4+(m-2)=m+2\) for pair equalization. For mixing, the curvature has the same factor count, as differentiating the envelope gives
\[
 \frac{\partial_x^2F_{m,s}(x)}{s(s-1)}
 =\frac{m+1}{m}x^{1/m-1}d_s(x^{1/m})^{-(m+2)}.
\]
The divided Jensen gap is a nonnegative weighted integral of this expression over first-sample values between the component samples and their mean, by Taylor's formula with integral remainder. For finite mixtures this follows termwise and for general mixtures by averaging the supporting-tangent remainder at the mean, with endpoint values obtained by continuity. Thus \(s^{m+2}\rho(s)\) is nondecreasing. Evaluating at \(j,k\) yields the lower bound.

For sharpness, mix two equal-rate chains with equal weights and first samples \(\delta,2\delta\) for the lower bound, or \(1-2\delta,1-\delta\) for the upper bound. The residuals are Jensen gaps of \(F_{m,s}\). The second-derivative formula and its positive integral representation show that their divided ratio at \(k,j\) tends to \((j/k)^{m+2}\) in the first case, and to one in the second: on the shrinking intervals the ratio of the denominator factors tends uniformly to \(j/k\) or one. This proves sharpness.
\end{proof}

\begin{proposition}[Fixed-mean order and variation]\label{prop:variance}
Conditional on success, with positive finite mean, the normalized waiting time \(Y\) dominates the \(m\)-stage Erlang law of the same mean in convex order. In particular, its squared coefficient of variation is at least \(1/m\) when the variance is finite, with equality only for that Erlang law. If success has positive probability, \(L_Y(s)^{-1/m}\) is concave on \(s>0\).
\end{proposition}
\begin{proof}
Condition on success and use the component representation of Lemma~\ref{lem:factor}. For a component the conditional mean given the operational times is \(\sum_i b_i V_i\), where \(b_i=\psi_i'(0+)\); include zeros for padding. Conditional Jensen first replaces its wait by this sum. Average the deterministic permutations of \((b_1,\ldots,b_m)\); the unit exponentials are independently identically distributed. Jensen then replaces the coefficients by their arithmetic mean while preserving the component mean. The expectation of a convex function of an Erlang wait with its mean as scale is convex in that scale. Averaging over successful components proves the fixed-mean statement (by truncation or nonnegative supporting-tangent remainder for possibly infinite convex expectations). The variance comparison follows by choosing the square. Equality with positive finite mean and finite second moment forces, successively, zero conditional variance of the drift-jump wait, equality of all \(m\) coefficients within each positive-weight component by Cauchy--Schwarz, and equality of the component means by the variance decomposition. The resulting law is precisely the specified Erlang law.

At \(s_0>0\) tilt the success law by \(e^{-s_0Y}/L_Y(s_0)\). Its path factors become \((1+\psi_i(s_0))/(1+\psi_i(s_0+t))\). These again have the drift/compound-Poisson form, since the rate of the jump measure is multiplied by \(e^{-s_0 u}/(1+\psi_i(s_0))\) and the drift by \(1/(1+\psi_i(s_0))\). Reweight the path components by their positive tilt transforms. Exponential tilting ensures finite moments of all orders. The same variance bound, applied to the tilted law, gives the second-derivative sign displayed in the introduction with \(L_Y\) in place of \(H\), proving concavity. For the all-failure law the reciprocal power is undefined.
\end{proof}

For instance, concavity gives \(p_2^{-1/m}\ge(p_1^{-1/m}+p_3^{-1/m})/2\) if the success probability is positive. Theorem~\ref{thm:convexorder} compares exponential scores at matched first probability, while Proposition~\ref{prop:variance} extends the fixed-mean PH comparison \cite{AS,OC} and the acyclic longest-path variance bound \cite[Corollary 1]{CommaultMocanu} to the simple-path cap for chains with loops and mixtures. The averaging of exponential coefficients and the mixture argument also have direct precedents in \cite[Lemmas 1--3]{OC}. The return-loop variance induction of Escola et al. \cite[Appendix A.1, Eqs.~(45)--(57)]{Escola} is a further direct antecedent. In their reduced network, prefixing a surviving successor's simple route by the removed state's departure edge gives a simple route in the original network. Thus for a path cap \(m>1\) the remaining cap is at most \(m-1\). For independent pre-final and final transit pieces with respective means \(A,B\), their variance argument then gives a conditional lower bound \(A^2+B^2/(m-1)\ge (A+B)^2/m\). A terminal successor has \(B=0\), and cap one uses the return piece alone. Conditioning on success and mixing by total variance and Jensen's inequality yield the corresponding path-cap variance estimate. This is a refinement of their induction, as opposed to an explicit path-cap theorem stated in their article. The present fixed-transform convex order and joint finite-deadline comparisons are different questions.

\subsection{A certified delayed-deadline test}\label{sec:headtest}

For the harmonic waiting law in \eqref{eq:target}, the first four raw moments are \(4,20,120,864\), from its transform derivatives at zero. The first three agree with unit-rate Erlang-four, whose fourth moment is \(840\). Thus the target has squared coefficient of variation \(1/4\). Proposition~\ref{prop:variance} excludes cap four as well as smaller caps if those moments are exactly known, since the variance equality would require the Erlang law.

The delayed-deadline test avoids estimation of high moments. Take \(Y=T/2\), \(m=4\), and \(\tau=4\) (delay eight in the original time units). Then \(p_1=1/5\). Integrating \eqref{eq:target} gives
\[
 q_4=1+e^{-4}\left[-1+\frac{\cos 4}{5}-\frac{3\sin 4}{5}\right].
\]
The expression \eqref{eq:headstart} gives the comparison value at \(x=1/5\). Using \(P_3\) as in \eqref{eq:headstart}, the equal-rate comparator is approximately \(0.983335\), and \(q_4\) is approximately \(0.987607\). The companion exact rational checker \nolinkurl{extensions/check_headstart_fixed.py} encloses the fourth root between \(66874030/10^8\) and \(66874031/10^8\), bounds the exponential series by a geometric remainder and the sine and cosine series by their alternating tails. It proves
\[
 q_4-G_{4,4}(1/5)>0.0042.
\]
Moreover monotonicity and concavity, \(G(0)=0\), and \(G\le1\) imply \(G(x+\epsilon)-G(x)\le\epsilon/x\) at \(x=1/5\). Hence absolute errors up to \(0.0006\) in both measured probabilities still leave a strict cap-four violation, since \(0.0006(1+5)<0.0042\). At this reference rate the three consecutive exact samples alone cannot distinguish cap four by Proposition~\ref{prop:covers}. The new experiment requires a delayed deadline in addition to the ordinary first sample; this is a distinct observation, and the comparison is conditional on the same preparation and waiting-time law. The numerical bounds here concern the synthetic harmonic target and exact analytic formulas, not measured fluorescence outcomes.

The finite-grid fits in Section~\ref{sec:applications} leave open whether delayed-deadline tests can exclude cap five at some rate.

\subsection{Separation for more general target densities}\label{sec:densityzero}

\begin{proposition}[Separation for a density vanishing near twice a positive time]\label{prop:densityzero}
Let the proper target law on \([0,\infty)\) have a nonnegative measurable density \(f\) continuous at \(t_0>0\), with \(f(t_0)>0\). Suppose that for some \(\gamma>1\), \(C\ge0\) and \(\delta>0\),
\[
 f(t)\le C|t-2t_0|^\gamma
 \quad\text{whenever } |t-2t_0|<\delta.
\]
For every finite path cap and every positive reference rate, the conclusion of Theorem~\ref{thm:sep} holds with this target.
\end{proposition}
\begin{proof}
Choose \(q>1\) with \((\gamma+1)(1-1/q)>2\), for instance \(q=2(\gamma+1)/(\gamma-1)\). In the H\"older step of Theorem~\ref{thm:sep}, the interval bound becomes
\[
 M(I)^2\le\Gamma(q+1)^{m/q}M(I+I)^{1-1/q}.
\]
For \(I=a[t_0-d,t_0+d]\), continuity at \(t_0\) gives target mass at least a positive constant times \(d\). The upper bound near \(2t_0\) gives mass at most a constant times \(d^{\gamma+1}\) on \(I+I\). Choosing sufficiently small \(d>0\) yields strict violation. Absolute continuity gives zero mass at the interval endpoints. After passing to \(Z=e^{-Y}\), the same continuous ramps approximate the two masses. The upper ramp may have zero target expectation; replacing it by \(\max(u,\eta)\) for sufficiently small \(\eta>0\) preserves the strict gap and makes that expectation positive. The tangent and polynomial steps of Theorem~\ref{thm:sep} then give a finite separator with positive coordinate-error tolerance, uniformly over the allowed mixtures.
\end{proof}
This proposition gives no quantitative grid-size bound without a separate approximation estimate.

\section{Scope, further extensions, and assurance}\label{sec:scope}

An exponential deadline can be generated independently after collecting verified timestamps. Each complete wait \(T_i\) then contributes the conditional score \(e^{-k\mu T_i}\), which averages over the virtual deadlines. With valid right censoring at \(C_i\) and no detected verdict by \(C_i\), retain an interval \([0,e^{-k\mu C_i}]\) for this score. Threshold errors and missed verdicts require their own measurement model. Estimates at different reference counts may use the same record, so confidence bounds must respect their dependence. A comparison should fix its starts, verdict, settings and handling of incomplete trials in advance.

Detector response can change the mathematical question. For example, if each emission is detected independently with fixed probability \(\eta\), and successive waits renew with identical law conditional on a trial specification, an upstream transform \(X\) becomes the recorded transform
\[
 h_\eta(X)=\frac{\eta X}{1-(1-\eta)X}.
\]
It is necessary to apply this map before averaging over specifications. A density zero in the upstream wait can disappear after thinning because a recorded wait can be the sum of several upstream waits. Thus the direct density-zero argument in Theorem~\ref{thm:sep} applies to the modeled verdict time. Calibrating a detector or recovering the upstream law requires additional assumptions. If every specification has a single deterministic start and a missed success returns to this same start with fixed detection probability, then splitting success edges into detected exits and reset edges preserves the cap: a simple successful route cannot revisit its start. This ensures that the bounds apply to recorded waits even at unknown fixed detection efficiency. For a randomized start, resetting to a newly sampled start can increase the cap. For example, original disjoint routes \(A\to C\to *\) and \(B\to D\to *\) each have cap two, whereas the new reset \(C\to B\) permits the four-edge route \(A\to C\to B\to D\to *\).

For a finite Markov model, a sufficient condition for coarse recording to preserve the Markov law is equality of the total rates to each other observed class and each terminal verdict across all microstates in a single observed class \cite{Buchholz}. The path bound can then be applied to that smaller graph. This condition and the theorem concern effective states. An arbitrary number of hidden transitions can take place within a class while its total rates out remain fixed. Theorem~\ref{thm:fit} gives a separate limitation even when the time and the verdict are recorded perfectly. Finitely many deadline samples alone cannot place an upper bound on an unrestricted fitting chain.

\subsection*{Research standard, status and verification}

This preprint follows the author's published research and verification protocol, the \emph{AI Assisted Mathematical Research Public Release Standard} (AIM-R), version 2.6, editorial edition 2 \cite{AIM}, and its organization and readability guide \cite{Readability}. The principal bounds, separation and interpolation results are presented provisionally. The companion \emph{Verification and Reproducibility Report} records independent reconstructions, exact rational certificates and the claim-to-statement crosswalk. Complete source verification used Lean 4.19.0 and mathlib at commit \texttt{c44e0c8}. Across the 630 modules (629 unchanged from the complete Revision 5 replay and one revised leaf separately rebuilt), 3,779 named declarations were audited, with transitive dependencies confined to \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The source, receipts and replay instructions are in \texttt{LEAN\_PROOF\_SOURCES\_R7.zip}. Claude Opus 5.6 independently reconstructed the numbered proofs, verified the numerical examples and rebuilt 273 source modules. Its focused follow-up accepted the corrected general-density argument, formal hypothesis and driver, rebuilding affected modules and checking two further density examples. Both reviews used the same model. A fresh evidence-blind ChatGPT (GPT-6.2) review of the initial Version 1 candidate reconstructed the principal arguments and audited the archive, ran nine of ten numerical programs successfully and performed additional checks. The original full Fable program exceeded its time budget; separate exact checkers covered the box and cover certificates. Its Lean replay was blocked by missing pinned tooling. This review was fresh at the session level, with OpenAI and GPT-family overlap with the contributors. The resulting local clarifications are documented in the companion report. A second complete external source replay, definitive priority and human mathematical examination remain open.

\paragraph{AI contributions.} OpenAI Codex developed and checked mathematics, integrated and verified formal proofs and certificates, compared literature and prepared the manuscript. Claude Fable (Anthropic) developed the closure, consecutive-setting reduction and certificates. Claude models (Anthropic) developed the convex-order extension, delayed-deadline tests, sharp residual and mean comparisons, further fits and Lean proofs across the separation, clock, Laplace and finite-closure arguments. ChatGPT (OpenAI) independently reviewed the mathematics, corrected the rate-direction error and contributed both revised verdict calculations. A fresh GPT-6.2 review reconstructed the mathematics, independently checked examples and identified the Escola et al. antecedent and its path-cap refinement, together with local scope and reproduction clarifications. Claude Opus 5.5 and 5.6 (Anthropic) provided substantive adversarial reviews, independently checking proofs and examples. Opus 5.6 identified and subsequently checked the general-density and reproduction repairs. Meta AI contributed scalar, product and Jensen-gap proofs and algebraic proof strategies. OpenAI API models contributed Lean development and repair suggestions. The verification report records the actual scope and limitations of these contributions.

\paragraph{Author and supporting material.} The author specified the scope, commissioned mathematical checks and directed preparation of this edition. The author is responsible for the manuscript and its corrections. The companion Version 1 support archive, \nolinkurl{Testing_bounds_on_Markov_path_length_V1_Support.zip}, includes the editable source, the \emph{Verification and Reproducibility Report} at \texttt{VERIFICATION\_REPORT.md}, the entry-point \nolinkurl{README.md}, the literature record and Node.js and Python certificate programs. The programs use exact integer or rational arithmetic. The extension certificates and Python replay programs are in the support archive under \texttt{extensions/}. The complete Lean source and audit archive is \texttt{LEAN\_PROOF\_SOURCES\_R7.zip} within the support ZIP. Access the \href{https://doi.org/10.5281/zenodo.25577508}{Theorem and hypothesis map} (\nolinkurl{CLAIM_CROSSWALK.json}) and the \href{https://doi.org/10.5281/zenodo.25577508}{Lean rebuild instructions} (\nolinkurl{README.md}) within that nested archive via this version-specific DOI. The examples use published estimates and synthetic target probabilities.

\paragraph{Rights and reuse.} Original material in this preprint and its accompanying support is dedicated to the public domain under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0 Universal}. Third-party material remains subject to its existing rights. Please cite the preprint when using its results.

\paragraph{Comments and Corrections.} Comments, questions and suggested corrections are welcome. For a specific result, please give the edition and statement or page through the author's feedback form at \url{https://tally.so/r/XxVr7O}. Released editions will be preserved and substantive corrections linked to the affected version under the author's research and verification protocol.

\appendix
\section{Hessian of the lower log boundary}\label{app:hessian}
In Lemma~\ref{lem:log}, put \(\Delta=v^2+vw+w^2+w\). Differentiation in \(\ell_1,\ell_2\) yields
\begin{align*}
 G_{11}&=\frac{(v+w)(w+1)}{w^2\Delta^2}
 \bigl[v^3-v^2w^2+v^2w+2vw^3+4vw^2+2vw+2w^4+4w^3+2w^2\bigr],\\
 \det\nabla^2G&=\frac{v^2(w+1)(v+w+1)}{w^2\Delta^3}
 \bigl[2w^3+2w^2+2vw^2-v^2w-2v^2\bigr].
\end{align*}
For \(0\le v\le w\), the first bracket is positive since \(v^2w^2\le vw^3\). In the second bracket, \(v^2w\le w^3\) and \(2v^2\le 2w^2\) give the lower bound \(w^3+2vw^2>0\). Thus the Hessian is positive semidefinite.


\small
\begin{thebibliography}{99}
\setlength{\itemsep}{2pt}
\setlength{\parskip}{0pt}
\interlinepenalty=10000

\bibitem{AS}
D. Aldous and L. Shepp.
The least variable phase type distribution is Erlang.
\emph{Communications in Statistics. Stochastic Models} 3 (1987), 467--473.
\href{https://doi.org/10.1080/15326348708807067}{doi:10.1080/15326348708807067}.

\bibitem{AlyBouzar}
E.-E. A. Aly and N. Bouzar.
On geometric infinite divisibility and stability.
\emph{Annals of the Institute of Statistical Mathematics} 52 (2000), 790--799.
\href{https://doi.org/10.1023/A:1017589613321}{doi:10.1023/A:1017589613321}.

\bibitem{Arnoldus}
H. F. Arnoldus and R. A. Riehle.
Waiting times, probabilities and the Q factor of fluorescent photons.
\emph{Journal of Modern Optics} 59 (2012), 1002--1015.
\href{https://doi.org/10.1080/09500340.2012.693634}{doi:10.1080/09500340.2012.693634}.

\bibitem{BaratoSeifert}
A. C. Barato and U. Seifert.
Skewness and kurtosis in statistical kinetics.
\emph{Physical Review Letters} 115 (2015), 188103.
\href{https://doi.org/10.1103/PhysRevLett.115.188103}{doi:10.1103/PhysRevLett.115.188103}.

\bibitem{AIM}
R. Barritz.
\emph{AI Assisted Mathematical Research Public Release Standard},
version 2.6, editorial edition 2.
Zenodo (2026).
\href{https://doi.org/10.5281/zenodo.23844700}{doi:10.5281/zenodo.23844700}.

\bibitem{Readability}
R.~Barritz, \emph{Organization and Readability Guide for AI-Assisted Mathematical Papers}, Zenodo (2026), \url{https://doi.org/10.5281/zenodo.23844043}.

\bibitem{BattagliolaPeralta}
M. L. Battagliola and O. Peralta.
Least-variable harmonic matrix-exponential distributions.
\href{https://arxiv.org/abs/2609.14612v1}{arXiv:2609.14612v1} (2026).

\bibitem{Buchholz}
P. Buchholz.
Exact and ordinary lumpability in finite Markov chains.
\emph{Journal of Applied Probability} 31 (1994), 59--75.
\href{https://doi.org/10.2307/3215235}{doi:10.2307/3215235}.

\bibitem{CommaultMocanu}
C. Commault and S. Mocanu.
Phase-type distributions and representations: Some results and open problems for system theory.
\emph{International Journal of Control} 76 (2003), 566--580.
\href{https://doi.org/10.1080/0020717031000114986}{doi:10.1080/0020717031000114986}.

\bibitem{Escola}
S. Escola, M. Eisele, K. D. Miller and L. Paninski.
Maximally reliable Markov chains under energy constraints.
\emph{Neural Computation} 21 (2009), 1863--1912.
\href{https://doi.org/10.1162/neco.2009.08-08-843}{doi:10.1162/neco.2009.08-08-843}.

\bibitem{Fujita}
Y.~Fujita, A generalization of the results of Pillai, \emph{Ann. Inst. Statist. Math.} \textbf{45} (1993), 361--365. \href{https://doi.org/10.1007/BF00775821}{doi:10.1007/BF00775821}.

\bibitem{HeZhangVera}
Q.-M. He, H. Zhang and J. C. Vera.
Majorization and extremal PH distributions.
In \emph{Matrix-Analytic Methods in Stochastic Models}, Springer Proceedings in Mathematics \& Statistics 27 (2013), 107--121.
\href{https://doi.org/10.1007/978-1-4614-4909-6_6}{doi:10.1007/978-1-4614-4909-6\_6}.

\bibitem{MomentBounds}
Q.-M. He, G. Horv\'ath, I. Horv\'ath and M. Telek.
Moment bounds of PH distributions with infinite or finite support based on the steepest increase property.
\emph{Advances in Applied Probability} 51 (2019), 168--183.
\href{https://doi.org/10.1017/apr.2019.7}{doi:10.1017/apr.2019.7}.

\bibitem{HorvathFit}
G. Horv\'ath. Explicit phase-type distribution fitting in Laplace transform domain.
\emph{Analytical and Stochastic Modelling Techniques and Applications} (ASMTA), 2007, pp.~1--6.
\url{https://www.scs-europe.net/conf/ecms2007/ecms2007-cd/ASMTA07.pdf}.

\bibitem{HorvathTelek}
I. Horv\'ath and M. Telek.
A constructive proof of the phase-type characterization theorem.
\emph{Stochastic Models} 31 (2015), 316--350.
\href{https://doi.org/10.1080/15326349.2015.1012912}{doi:10.1080/15326349.2015.1012912}.

\bibitem{MixedErlang}
M. A. Johnson and M. R. Taaffe.
Matching moments to phase distributions: mixtures of Erlang distributions of common order.
\emph{Communications in Statistics. Stochastic Models} 5 (1989), 711--743.
\href{https://doi.org/10.1080/15326348908807131}{doi:10.1080/15326348908807131}.

\bibitem{Lawler}
G. F. Lawler.
Topics in loop measures and the loop-erased walk.
\emph{Probability Surveys} 15 (2018), 28--101. \href{https://doi.org/10.1214/17-PS293}{doi:10.1214/17-PS293}.

\bibitem{LiValleriani}
X. Li, A. B. Kolomeisky and A. Valleriani.
Pathway structure determination in complex stochastic networks with non-exponential dwell times.
\emph{Journal of Chemical Physics} 140 (2014), 184102.
\href{https://doi.org/10.1063/1.4874113}{doi:10.1063/1.4874113}.

\bibitem{Lindqvist}
B. H. Lindqvist.
Phase-type models for competing risks, with emphasis on identifiability issues.
\emph{Lifetime Data Analysis} 29 (2023), 318--341.
\href{https://doi.org/10.1007/s10985-022-09547-7}{doi:10.1007/s10985-022-09547-7}.

\bibitem{MaierOC}
R. S. Maier and C. A. O'Cinneide.
A closure characterisation of phase-type distributions.
\emph{Journal of Applied Probability} 29 (1992), 92--103.
\href{https://doi.org/10.2307/3214794}{doi:10.2307/3214794}.

\bibitem{Miclo}
L. Miclo.
On absorption times and Dirichlet eigenvalues.
\emph{ESAIM: Probability and Statistics} 14 (2010), 117--150.
\href{https://doi.org/10.1051/ps:2008037}{doi:10.1051/ps:2008037}.

\bibitem{Mocanu}
\c{S}. Mocanu and C. Commault.
Sparse representations of phase-type distributions.
\emph{Communications in Statistics. Stochastic Models} 15 (1999), 759--778.
\href{https://doi.org/10.1080/15326349908807561}{doi:10.1080/15326349908807561}.

\bibitem{NorrisPeresZhai}
J. Norris, Y. Peres and A. Zhai.
Surprise probabilities in Markov chains.
\emph{Combinatorics, Probability and Computing} 26 (2017), 603--627.
\href{https://doi.org/10.1017/S0963548317000074}{doi:10.1017/S0963548317000074};
\href{https://arxiv.org/abs/1408.0822v1}{arXiv:1408.0822v1}.

\bibitem{OC}
C. A. O'Cinneide.
Phase-type distributions and majorization.
\emph{Annals of Applied Probability} 1 (1991), 219--227.
\href{https://doi.org/10.1214/aoap/1177005935}{doi:10.1214/aoap/1177005935}.

\bibitem{Utsumi}
Y. Utsumi, D. S. Golubev, M. Marthaler, K. Saito, T. Fujisawa and G. Sch\"on.
Bidirectional single-electron counting and the fluctuation theorem.
\emph{Physical Review B} 81 (2010), 125331.
\href{https://doi.org/10.1103/PhysRevB.81.125331}{doi:10.1103/PhysRevB.81.125331};
\href{https://arxiv.org/abs/0908.0229v1}{arXiv:0908.0229v1}.

\bibitem{VallerianiLi}
A. Valleriani, X. Li and A. B. Kolomeisky.
Unveiling the hidden structure of complex stochastic biochemical networks.
\emph{Journal of Chemical Physics} 140 (2014), 064101.
\href{https://doi.org/10.1063/1.4863997}{doi:10.1063/1.4863997}.

\bibitem{Zhang}
K. Zhang.
How much rate heterogeneity can finite kinetic data hide?
\href{https://arxiv.org/abs/2611.36950v2}{arXiv:2611.36950v2} (2026).

\end{thebibliography}
\end{document}